\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,textwidth=6.25in,textheight=8.72in,headheight=15pt,
            headsep=17pt,footskip=29pt,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{newpxtext,newpxmath}
\usepackage{microtype,booktabs,fancyhdr,needspace}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\definecolor{ink}{HTML}{1E4058}
\definecolor{teal}{HTML}{00675E}
\definecolor{rust}{HTML}{934622}
\usepackage[backend=biber,style=numeric,sorting=nyt,doi=false,maxbibnames=9]{biblatex}
\DeclareFieldFormat{postnote}{#1}
\DeclareFieldFormat[article,book,inproceedings,incollection,misc]{title}{%
  \iffieldundef{doi}
    {\iffieldundef{url}{\mkbibemph{#1}}{\href{\thefield{url}}{\mkbibemph{#1}}}}
    {\href{https://doi.org/\thefield{doi}}{\mkbibemph{#1}}}}
\DeclareFieldFormat{url}{\iffieldundef{doi}{}{\href{#1}{Author's version}}}
\DeclareFieldFormat{eprint:arxiv}{\href{https://arxiv.org/abs/#1}{\mbox{arXiv:#1}}}
\DeclareFieldFormat{journaltitle}{#1\isdot}
\DeclareFieldFormat[article]{volume}{\mkbibbold{#1}}
\DeclareFieldFormat[article]{eid}{Art.~#1}
\renewbibmacro*{in:}{\ifentrytype{article}{}{\printtext{\bibstring{in}\intitlepunct}}}
\usepackage[colorlinks,linkcolor=ink,citecolor=teal,urlcolor=teal]{hyperref}
\hypersetup{pdftitle={Kronecker coefficients for partitions of bounded Durfee rank},
 pdfauthor={Nicholas Coleman and Dmitrii V. Pasechnik},
 pdfkeywords={Kronecker coefficients, Durfee rank, fixed-parameter tractability, double hooks}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{conj}[theorem]{Conjecture}
\newcommand{\K}{2^{O(k\log(k+1))}}

\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\one}{\mathbf 1}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\Ind}{Ind}

\DeclareMathOperator{\Hom}{Hom}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\HH}[1]{H_{#1}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Kronecker coefficients for partitions of bounded Durfee rank\par}
\vspace{10pt}
{\large \href{mailto:ncole.gresearch@gmail.com}{
Nicholas Coleman}\footnote{SelfAdjoint LLC}
 \qquad \href{mailto:dima@pasechnik.info}{Dmitrii V. Pasechnik}\footnote{Northwestern University, Evanston IL, USA. Support by OpenAI in form of an Academic Researcher ChatGPT licence is gratefully acknowledged.}
 \par
 and \href{https://openai.com/index/gpt-6-astra/}{GPT-6 Astra model, OpenAI}}
\end{center}

\begin{abstract}
Let $\lambda,\mu,\nu$ be partitions of $n$ of Durfee rank at most $k$,
given by their Frobenius coordinates in binary, and let
$L=\lceil\log_2(n+1)\rceil$. We compute the Kronecker coefficient
$g(\lambda,\mu,\nu)$ in $\K L\log^2(L+1)$ bit operations.
A signed sum over three-dimensional arrays reduces the problem to
tracking at most $6k$ carries in binary addition. For a fixed pair of
partitions we compute the multiplicities of all $n$ hooks together in
$\K nL$ bit operations. For each fixed $k\ge2$ this is optimal in $n$
for explicit binary output. We prove a sharp quartic bound for two
double hooks and characterize equality. For general $k$ the largest
multiplicity of a hook with shorter arm or leg of length $b$ has order
$(b+1)^{2k(k-1)}$. The array formula also proves a conjecture of Pak
and Panova on simultaneous growth of rows and columns.
\end{abstract}

\section{Introduction}\label{sec:intro}
A partition $\lambda\vdash n$ is a weakly decreasing list of positive
integers with sum $n$. Its Young diagram has $\lambda_i$ boxes in row
$i$, and exponents denote repeated parts \cite[I, \S1]{Macdonald}.
The complex Specht modules $S^\lambda$ \cite[\S7.1]{JK} give all
irreducible representations of $S_n$ up to isomorphism \cite[Thm.~4.3]{FH}.
The \emph{Kronecker coefficient}
\[
 g(\lambda,\mu,\nu)=
 \dim\Hom_{S_n}\bigl(S^\nu,S^\lambda\otimes S^\mu\bigr),
 \qquad \lambda,\mu,\nu\vdash n ,
\]
is the multiplicity of $S^\nu$ for the diagonal action of $S_n$.
It is symmetric in all three arguments \cite[I, \S7, pp.~115--116]{Macdonald}.

The \emph{Durfee rank} $d=d(\lambda)=\max\{i:\lambda_i\ge i\}$ is
the side length of the largest square in the diagram
\cite[\S1.8, Fig.~1.18]{Stanley}. A diagram with many rows and columns
can have very small rank. Indeed, a \emph{hook}
$\HH a=(n-a,1^a)$, $0\le a<n$, has rank one for every leg length $a$.
Writing $\lambda'_i$ for the length of column $i$, the
\emph{Frobenius coordinates} \cite[I, \S1, p.~3]{Macdonald} are the
arm and leg lengths at the diagonal boxes,
\[
 (p_1,\ldots,p_d\mid q_1,\ldots,q_d),\qquad
 p_i=\lambda_i-i,\qquad q_i=\lambda'_i-i .
\]
Thus $\HH a$ has coordinates $(n-1-a\mid a)$, excluding the corner
\cite[VI, \S6, p.~337]{Macdonald}. Put $L=\lceil\log_2(n+1)\rceil$,
the bit length of $n$. We count bit operations.

\begin{theorem}[Main theorem]\label{thm:main}
Let $n,k\ge1$. The inputs are partitions of $n$ of Durfee rank at most
$k$, specified by binary Frobenius coordinates.
\begin{enumerate}
\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}
\item[\textup{(i)}] Given $\lambda,\mu,\nu$, one can compute
$g(\lambda,\mu,\nu)$ in $\K L^2$ bit operations using additions and
subtractions for the counts, or in $\K L\log^2(L+1)$ bit operations
using fast integer multiplication.
\item[\textup{(ii)}] Given $\lambda,\mu$, one can list
$\bigl(g(\lambda,\mu,\HH a)\bigr)_{a=0}^{n-1}$ in $\K nL$ bit
operations, writing each entry in binary.
\end{enumerate}
All algorithms are deterministic. The constants in the exponents
are independent of $n$ and $k$.
\end{theorem}

\subsection{The computational problem}\label{sec:context}
Theorem~\ref{thm:main}(i) makes the problem \emph{fixed-parameter
tractable} in the Durfee rank. This means that the running time is
bounded by a function of the parameter times a polynomial in the input
length whose degree is independent of the parameter
\cite[Chs.~1 and 14]{FG}. Each diagram uses at most $2k$ integers of
at most $L$ bits each. Conversely, $n=\sum_i(p_i+q_i+1)$, so its bit
length is bounded by a constant times the input length.

\paragraph{Previous bounds.}
For a fixed number of rows, Christandl, Doran and Walter
\cite[Cor.~I.4]{CDW} proved polynomial time in $\log n$.
For at most $\ell$ rows and largest part at most $M$,
Pak and Panova \cite[Lemma~5.4]{PPcomplex} obtained a bound of
$(\ell\log M)^{O(\ell^3\log\ell)}$ for $\ell,M\ge2$.
See also the vector partition formula of Mishna and Trandafir
\cite[Thm.~1.5]{MT}. Even the hook $(m+1,1^m)$ has $m+1$ rows
and $m+1$ columns, so transposing the diagram does not bound its
number of rows.

For Durfee rank bounded by a fixed $k$, Panova
\cite[Prop.~5.18]{Survey} states a running time of $O(n^{4k^3})$.
The discussion immediately following that proposition expresses
doubt that a bound polynomial in $\log n$ extends to this setting.
Theorem~\ref{thm:main}(i) gives such a bound. In a later paper
\cite[\S\S7.5--7.6]{Panova}, Panova asks how to compute the hook
case efficiently. With $n$ in unary, the question is whether, for
each fixed $k$, a classical algorithm can compute $g(\lambda,\mu,(n-a,1^a))$
exactly in time polynomial in $n$ for $d(\lambda),d(\mu)\le k$ and
arbitrary input $0\le a<n$. The survey's bound already covers this
case. Theorem~\ref{thm:main}(ii) computes all $n$ values together.

\paragraph{Why the rank controls the computation.}
Expanding the three Schur functions in hooks gives pairs of blocks
carrying trivial and sign characters. Their triple intersections
form an array with up to $8k^3$ entries. In each pair the two sizes
have prescribed sum and the second has a prescribed upper bound.
This leaves two constraints per diagonal box. The entries restricted
to zero or one determine the variable part of the sign.

We read the constraints from the least significant bit upwards.
Partial assignments with the same carries admit exactly the same
continuations, so we add their signed counts. There are at most $6k$
carries, each bounded by $8k^2$. Each digit acts by a matrix on this
table of counts. Multiplying adjacent matrices in a balanced tree
gives the faster bound in Theorem~\ref{thm:main}(i). For a hook,
only one right-hand side varies with $a$. All leg lengths congruent
modulo $2^j$ share the computation of the first $j$ digits.

\paragraph{Size of the output.}
Even in rank two a single answer can require $\Theta(L)$ bits.
Thus for fixed $k\ge2$ the faster bound is within a factor of order
$\log^2(L+1)$ of the cost of writing the answer in the worst case.
Indeed, put $s=\lfloor n/3\rfloor$ and $\rho=(n-s,s)$ for $n\ge6$.
Then $g(\rho,\rho,\rho)=\lfloor s/2\rfloor+1$.
Let $X_j$ be the permutation character on $j$-subsets of an $n$-element
set. By Pieri's rule \cite[I, (5.16) and \S7]{Macdonald}, $S^\rho$ has
character $X_s-X_{s-1}$. Averaging a product of three $X_j$'s counts
orbits of triples of subsets, determined by the eight membership
counts. Since $3s\le n$, the number outside the union is determined
and nonnegative. Taking three differences cancels the singleton
factors $(1-x)^{-1},(1-y)^{-1},(1-z)^{-1}$, leaving
\[
 [x^s y^s z^s]\frac{1}{(1-xy)(1-xz)(1-yz)(1-xyz)}.
\]
The three pair exponents must be equal, with common value between
zero and $\lfloor s/2\rfloor$.

\subsection{A matrix formula for the hook polynomial}\label{sec:hookintro}
For a fixed pair $\lambda,\mu$ of ranks $d,e$ respectively, the list in
Theorem~\ref{thm:main}(ii) is the coefficient sequence of
\[
        G_{\lambda,\mu}(t)=\sum_{a=0}^{n-1}g(\lambda,\mu,\HH a)t^a .
\]
There is a direct formula for this polynomial using only matrices.
We describe it here because it also explains how an intersection
of blocks contributes to a hook multiplicity.

Let $(p_1,\ldots,p_d\mid q_1,\ldots,q_d)$ be the Frobenius
coordinates of $\lambda$.
For $\sigma\in S_d$ and integers $0\le k_i\le q_{\sigma(i)}$, define
a list $R$ of length $2d$ and its sign
\begin{equation}\label{eq:list}
 R_{2i-1}=p_i+q_{\sigma(i)}+1-k_i,\qquad R_{2i}=k_i,\qquad
 \varepsilon_R=\sgn(\sigma)(-1)^{\sum_i(q_{\sigma(i)}-k_i)}.
\end{equation}
The entries sum to $n$ since the diagonal hooks partition the diagram.
Form $S,\varepsilon_S$ independently from $\mu$ by the same rule.
Sum over all choices, retaining repetitions. Keep zero entries in place
since the parity of the index matters.

Let $\mathcal M(R,S)$ consist of the $2d\times 2e$ nonnegative integer
matrices $M=(m_{ij})$ with row sums $R$ and column sums $S$.
Number rows and columns from one. Put
\[
 h(M)=\#\{(i,j):m_{ij}>0\},\qquad
 w(M)=\sum_{\substack{i\not\equiv j\pmod 2\\m_{ij}>0}}(m_{ij}-1).
\]
Thus $h(M)$ counts occupied cells. To obtain $w(M)$, subtract one
from each positive entry whose indices have opposite parity and sum
the resulting differences.

\begin{theorem}\label{thm:algorithm}
For $\lambda,\mu\vdash n$, $n\ge1$ and $0\le a<n$,
\begin{equation}\label{eq:finite}
 g(\lambda,\mu,\HH a)=\sum_{R,S}\varepsilon_R\varepsilon_S
       \sum_{M\in\mathcal M(R,S)}
         \binom{h(M)-1}{a-w(M)} .
\end{equation}
Here $\binom{h}{k}=0$ if $k<0$ or $k>h$. The sum has at most
$d!\,e!\,(n+1)^{4de-d-e+1}$ terms, each of absolute value at most
$2^{4de-1}$.
\end{theorem}

By the binomial theorem, a matrix $M$ contributes
$\varepsilon_R\varepsilon_S t^{w(M)}(1+t)^{h(M)-1}$ to
$G_{\lambda,\mu}(t)$.
Since $w(M)\le n-h(M)$, the degree is at most $n-1$. Each matrix
contributes to just $h(M)\le4de$ consecutive coefficients.

\paragraph{Example.}
For $\lambda=\mu=(2,1)$ we have $p_1=q_1=1$. The two choices in
\eqref{eq:list} give $(2,1)$ with sign $+1$ and $(3,0)$ with sign $-1$.
For $R=S=(2,1)$ the possible matrices are
$\left(\begin{smallmatrix}2&0\\0&1\end{smallmatrix}\right)$ and
$\left(\begin{smallmatrix}1&1\\1&0\end{smallmatrix}\right)$.
Both have $w=0$ and their respective values of $h$ are $2$ and $3$.
Each mixed pair contributes $-(1+t)$, and $R=S=(3,0)$ contributes $1$.
The hook polynomial is therefore
\[
 (1+t)+(1+t)^2-2(1+t)+1=1+t+t^2 .
\]
Thus each of the three hooks of size three occurs once.

For $d=e=r$ the exponent $4r^2-2r+1$ in the term count comes
from enumerating the margins and the free entries of a matrix.
Theorem~\ref{thm:main} avoids that enumeration. The combinatorial
rules of Blasiak \cite[Thm.~3.5]{Blasiak} and Liu
\cite[Thm.~4.2]{Liu} describe the same coefficients using tableaux.

\subsection{Extremal hook multiplicities}\label{sec:extremal}
As in
Rosas \cite[p.~165, item~3]{Rosas} and \cite[\S5.3]{PPtables}, we
reserve \emph{double hook} for rank exactly two, namely
$(A,B,2^C,1^D)$ with $A\ge B\ge2$ and $C,D\ge0$. The broader
usage in \cite[\S1.2, after Thm.~1.4]{PP} includes hooks. Our
maxima include both ranks.

We use $M_r(n,a)$ for the maximum with the hook fixed, and $b$ for
the shorter of its two lengths. For $r\ge1$ put
\[
 M_r(n,a)=
 \max_{\substack{\lambda,\mu\vdash n\\d(\lambda),\,d(\mu)\le r}}
      g(\lambda,\mu,\HH a),\qquad b=\min\{a,n-1-a\}.
\]
For the transpose $\lambda'$ we have
$S^{\lambda'}\simeq S^\lambda\otimes\sgn$
\cite[I, \S7, Ex.~2]{Macdonald}. Two sign twists cancel, so
$g(\lambda,\mu,\HH a)=g(\lambda,\mu',\HH{n-1-a})$.
In particular $M_r(n,a)=M_r(n,b)$.

A partition $\xi$ lies in the $(k,\ell)$-hook if $\xi_{k+1}\le\ell$
\cite[Def.~2.10]{CW}.
In particular, the $(r,r)$-hook consists of all partitions of rank
at most $r$. Regev \cite{Regev} proved polynomial bounds for products
in a fixed hook. For two double hooks and a hook constituent, Pak
and Panova first gave a bound using contingency tables
\cite[Prop.~5.9]{PPtables} and subsequently a polynomial bound
in terms of $n$ \cite[Thm.~1.4 and the following discussion]{PP}.
We determine the order in $b$, uniformly even when $b$ is much smaller
than $n$.

\begin{theorem}\label{thm:max}
For each $r\ge1$ there are constants $c_r,C_r>0$ such that for all
$n\ge1$ and all $0\le a<n$,
\[
   c_r(b+1)^{2r(r-1)}\le M_r(n,a)\le C_r(b+1)^{2r(r-1)}.
\]
\end{theorem}

In rank one this agrees with the classical formulas for products of
hooks \cite{Remmel,Rosas}. For rank two we define
\begin{equation}\label{eq:Q}
 Q(j)=\frac{j^4+2j^3-4j^2+19j+3+3(-1)^{j(j+1)/2}}{6}.
\end{equation}
On each residue class modulo four, $Q$ agrees with a polynomial.
Thus $Q$ is a quasipolynomial with quasiperiod four
\cite[\S4.4]{Stanley}. Its first values are
$1,3,9,27,67,145$.\par

\begin{theorem}\label{thm:four}
For all $n$ and $a$ as above, $M_2(n,a)\le Q(b)$. For $b>0$,
\[
   M_2(n,a)=Q(b)\quad\Longleftrightarrow\quad
   n\ge 6\lceil b/2\rceil+4 .
\]
If $a>b$, replace $(\mu,\HH a)$ by $(\mu',\HH{n-1-a})$. For $b>0$ a pair
attains the bound exactly when
\begin{equation}\label{eq:gaps}
 \lambda=\mu=(A,B,2^C,1^D),\qquad
 \min\{A-B,B-2,C,D\}\ge\lceil b/2\rceil.
\end{equation}
For $b=0$ equality holds exactly when the resulting two partitions agree.
\end{theorem}

\begin{cor}[Cost of listing the hooks]\label{cor:output}
For every fixed $k\ge2$ the worst-case bit complexity of listing the
$n$ hook multiplicities individually in binary is $\Theta(nL)$.
\end{cor}
\begin{proof}
The upper bound is Theorem~\ref{thm:main}(ii). For $n\ge10$ write
$n=6m+4+t$ with $0\le t<6$. Take
\[
             \lambda=\mu=(2m+2+t,m+2,2^m,1^m).
\]
The four gaps in \eqref{eq:gaps} are $m+t,m,m,m$.
For $m\le a\le2m$ we have $b=a$ and $\lceil b/2\rceil\le m$.
Theorem~\ref{thm:four} therefore gives $g(\lambda,\mu,\HH a)=Q(a)$
throughout this interval. As $n$ grows, each of these $\Theta(n)$
integers is $\Theta(n^4)$ and takes $\Theta(L)$ bits to write.
\end{proof}

For $m\ge0$ the self-conjugate partition
\[
 \lambda_m=(2m+2,m+2,2^m,1^m)\vdash 6m+4
\]
has $A-B=B-2=C=D=m$. By Theorem~\ref{thm:four}, its square
attains $Q(a)$ for every $0\le a\le 2m$. At the next leg the
multiplicity drops below the bound by a linear function of $m$.

\begin{prop}\label{prop:next}
For every $m\ge0$,
\[
        g(\lambda_m,\lambda_m,\HH{2m+1})=Q(2m+1)-(6m+3).
\]
\end{prop}

For example, $\lambda_{10}$ has size $64$. Its square contains
$(44,1^{20})$ with multiplicity $Q(20)=29\,131$, the largest possible
among pairs of rank at most two. The multiplicity of $(43,1^{21})$
in the same square is $Q(21)-63=35\,210$. At the other end of the range,
$Q(2)=9$ agrees with the corner formula
$g(\xi,\xi,\HH2)=(c-1)^2$ for a diagram with $c=4$ removable corners
\cite[Prop.~5.1]{BB}.

\paragraph{Two uses of intersection matrices.}
For two ordered set partitions, the $(i,j)$ entry of their
intersection matrix is the size of the intersection of block $i$
of the first with block $j$ of the second. In \eqref{eq:finite}
the signs arise from expanding two characters, and cancellation
makes the formula difficult to use for upper bounds. For the maximum
we apply the same matrix count to boxes removed from the diagrams.
When the row and column ends are sufficiently far apart, the resulting
sum has nonnegative coefficients. The free entries form a flow on a
bipartite graph. The dimension of the space of flows explains the
exponent in Theorem~\ref{thm:max}. For double hooks the graph is a
square, and its symmetries allow us to locate the largest coefficient.

\section{Diagrams and characters}\label{sec:prelim}

We follow Macdonald \cite[I, \S1, pp.~1--5]{Macdonald} for partitions
and Young diagrams. For $\lambda=(\lambda_1,\ldots,\lambda_\ell)\vdash n$
write $|\lambda|=n$ and $\ell(\lambda)=\ell$. We append zero parts as
needed. In the English convention the boxes $(i,j)$ with
$1\le j\le\lambda_i$ form row $i$, with rows numbered from the top.
The \emph{conjugate} or transpose $\lambda'$ has parts
$\lambda'_j=\#\{i:\lambda_i\ge j\}$. For $\alpha_i\le\lambda_i$ for
all $i$ we write $\alpha\subseteq\lambda$ and call the set difference
$\lambda/\alpha$ a skew diagram. Macdonald writes $\lambda-\alpha$
for this diagram.

\subsection{Two descriptions of a diagram}\label{sec:coordinates}
Recall the Frobenius coordinates of $\lambda$
\[
 (p_1,\ldots,p_d\mid q_1,\ldots,q_d),\qquad
 p_i=\lambda_i-i,\quad q_i=\lambda'_i-i,\quad d=d(\lambda).
\]
We use $p_i,q_i$ for Macdonald's $\alpha_i,\beta_i$
\cite[I, \S1, p.~3 and Ex.~1]{Macdonald}. The hook at
$(i,i)$ consists of that box, the $p_i$ boxes to its right (the arm)
and the $q_i$ below it (the leg). These hooks partition
the diagram, so $\sum_i(p_i+q_i+1)=n$. In particular $(p\mid q)$ denotes $(p+1,1^q)$.

Removing the Durfee square leaves two partitions, say $\rho$ to
the right and $\tau$ below \cite[proof of Prop.~1.8.6(b)]{Stanley}.
To measure both extensions from the boundary of the square, we read
$\rho$ by rows and $\tau$ by columns. Padding $\rho$ and $\tau'$ to
length $d$ with zeros, we put
\begin{equation}\label{eq:lengths}
   u(\lambda)=(\rho\mid\tau')=(\lambda_1-d,\ldots,\lambda_d-d\mid
               \lambda'_1-d,\ldots,\lambda'_d-d).
\end{equation}
Thus $u_i=p_i-(d-i)$ and $u_{d+i}=q_i-(d-i)$ for $1\le i\le d$.
Within each weakly decreasing list we call the differences of
successive entries the \emph{gaps}, including the difference of the
last entry from zero. We write $K(\lambda)$ for the least of these
$2d$ gaps.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.36cm,y=-.36cm,baseline=0pt]
\foreach \dx in {0,15}{
 \begin{scope}[shift={(\dx,0)}]
 \ifnum\dx=0
 \fill[ink!18] (0,0) rectangle (6,1) (0,1) rectangle (1,6);
 \fill[teal!24] (1,1) rectangle (4,2) (1,2) rectangle (2,4);
 \else
 \fill[ink!22] (0,0) rectangle (2,2);
 \fill[teal!20] (2,0) rectangle (6,1) (2,1) rectangle (4,2);
 \fill[rust!19] (0,2) rectangle (1,6) (1,2) rectangle (2,4);
 \fi
 \foreach \i/\len in {0/6,1/4,2/2,3/2,4/1,5/1}
  \foreach \j in {1,...,\len} \draw[ink,thin] (\j-1,\i) rectangle (\j,\i+1);
 \ifnum\dx=0
 \fill[ink] (.5,.5) circle(2pt) (1.5,1.5) circle(2pt);
 \node at (3,7.1) {$ (5,2\mid5,2)$};
 \else
 \draw[ink,very thick] (0,0) rectangle (2,2);
 \node at (3,7.1) {$ (4,2\mid4,2)$};
 \fi
 \end{scope}
}
\end{tikzpicture}
\caption{The partition $\lambda_2=(6,4,2,2,1,1)$. On the left are
the two diagonal hooks and their Frobenius coordinates. On the right
are the Durfee square and the lengths $u(\lambda_2)$. Each of the four
gaps equals two.}\label{fig:diagram}
\end{figure}

For a double hook the two lists are $(A-2,B-2)$ and $(C+D,C)$, so
$K(\lambda)=\min\{A-B,B-2,D,C\}$. A gap measures how many boxes can
be removed from the end of one row or column before reaching the next one
or the square itself.

\subsection{Symmetric functions and restriction}\label{sec:symmetric}
The Frobenius characteristic sends the character of $S^\lambda$ to the
Schur function $s_\lambda$. It takes induction of the external tensor
product from $S_u\times S_v$ to $S_{u+v}$ to ordinary multiplication
of symmetric functions \cite[I, (7.2)--(7.6)]{Macdonald}. The Hall
inner product $\ip{\cdot}{\cdot}$ makes the Schur functions
orthonormal \cite[I, (4.5) and (4.8)]{Macdonald}.

We follow Macdonald \cite[I, (5.1)--(5.3)]{Macdonald} for
Littlewood--Richardson coefficients and skew Schur functions.
For $\alpha\vdash u$, $\beta\vdash v$ and $\lambda\vdash u+v$ the
same coefficients occur in the two expansions
\[
 s_\alpha s_\beta=\sum_{\lambda\vdash u+v}
              c^\lambda_{\alpha\beta}s_\lambda,\qquad
 s_{\lambda/\alpha}=\sum_{\beta\vdash v}
              c^\lambda_{\alpha\beta}s_\beta .
\]
By Frobenius reciprocity \cite[Cor.~3.20]{FH},
$c^\lambda_{\alpha\beta}$ is also the multiplicity of
$S^\alpha\boxtimes S^\beta$ in the restriction of $S^\lambda$ to
$S_u\times S_v$. Here $\boxtimes$ means that each group acts on its
own tensor factor. The usual involution $\omega(s_\lambda)=s_{\lambda'}$
takes $s_{\lambda/\alpha}$ to $s_{\lambda'/\alpha'}$
\cite[I, (3.8) and (5.6)]{Macdonald}, so
$c^{\lambda'}_{\alpha'\beta'}=c^\lambda_{\alpha\beta}$.

The complete and elementary symmetric functions $h_k=s_{(k)}$ and
$e_k=s_{(1^k)}$ correspond to the trivial and sign characters
\cite[I, (3.8)--(3.9) and \S7, Ex.~1]{Macdonald}. We set
$h_0=e_0=1$ and $h_k=e_k=0$ for $k<0$. By the Pieri rules
\cite[I, (5.16)--(5.17)]{Macdonald}, multiplication by $h_k$ adds
$k$ boxes with no two in the same column (a horizontal strip), and
multiplication by $e_k$ adds $k$ boxes with no two in the same row
(a vertical strip). Each allowed diagram occurs once.

We will repeatedly use the factorization in \cite[I, (5.7)]{Macdonald}.
The function $s_{\lambda/\alpha}$ vanishes if
$\alpha\not\subseteq\lambda$. Otherwise, components sharing neither
rows nor columns contribute separate factors, since their tableaux
can be filled independently.

\subsection{Young subgroups and their intersections}\label{sec:mackey}
For a list $R=(R_1,\ldots,R_s)$ of nonnegative integers summing to $n$,
let $S_R=\prod_i S_{R_i}$ be the subgroup of $S_n$ preserving the
blocks of an ordered set partition with these sizes. This is a
\emph{Young subgroup} \cite[\S1.3]{JK}. We allow empty blocks, with
$S_0$ trivial. Give each block either the trivial or the sign character
and induce their external tensor product to $S_n$. If $\nu$ lists
the sizes of the trivial blocks and $\mu$ those of the sign blocks,
this \emph{signed Young permutation module} is isomorphic to
$W_{\nu\mid\mu}$ in Cheng and Wang \cite[(3.12)]{CW}. By \S\ref{sec:symmetric}
its characteristic is the product of the corresponding $h_{R_i}$
and $e_{R_i}$.

Consider two such modules with lists $R,S$. Once the first block
partition is fixed, the relative position of the second is determined,
up to permutations inside the first blocks, by the matrix
$M=(m_{ij})$ of intersection sizes. Its row and column sums, called
its \emph{margins}, are $R,S$. Conversely, each such matrix gives one
orbit of pairs, with stabilizer $\prod_{ij}S_{m_{ij}}$. This is the
usual parametrization of the double cosets $S_R\backslash S_n/S_S$
by matrices \cite[Thm.~1.3.10]{JK}.
On each cell the two block characters multiply. Thus the tensor
product is a direct sum, over these matrices, of modules induced from
the cell stabilizers with those product characters. This is Mackey's
tensor product theorem \cite[p.~325]{CR}. It also follows by
grouping the tensor products of the coset basis lines into orbits.

In particular, the inner product of the two characters counts the
matrices in which
\begin{equation}\label{eq:cap}
 m_{ij}\le1 \quad\text{whenever the two block characters differ}.
\end{equation}
Indeed, by Frobenius reciprocity each orbit contributes one invariant
if its stabilizer character is trivial and none otherwise. A sign
character of $S_m$ is trivial precisely for $m=0,1$.
After grouping the trivial blocks first and padding with empty blocks,
these are the matrices $M(m\mid n,r)$ of Du and Rui
\cite[Prop.~3.2 and Thm.~5.8 at $q=1$]{DR}. In their notation $m,n$
count blocks of the two kinds and $r$ is the total size.

\section{A signed array formula for three partitions}\label{sec:arraysintro}
To bound the size of a Kronecker coefficient, Pak and Panova
\cite[\S4.1, (4.3)--(4.4) and proof of Thm.~1.4]{PP}
replace a Schur function by a Schur-positive product containing it
as a summand. To obtain an exact count we expand all three Schur
functions, retaining the signs in each expansion.

\subsection{Expanding each Specht character}\label{sec:blocks}
Let $(p_1,\ldots,p_d\mid q_1,\ldots,q_d)$ be the Frobenius coordinates
of $\lambda$. Both the Giambelli determinant in Frobenius coordinates
and the alternating expansion of each hook appear in
\cite[I, \S3, Ex.~9, p.~47]{Macdonald}. In our notation they read
\begin{equation}\label{eq:giambelli}
 s_\lambda=\det\!\bigl(s_{(p_i\mid q_j)}\bigr)_{1\le i,j\le d},
 \qquad
 s_{(p\mid q)}=\sum_{k=0}^q(-1)^{q-k}h_{p+q+1-k}e_k .
\end{equation}
The second identity follows by applying Pieri to each product on the
right. The intermediate hooks occur twice with opposite signs.
Campbell \cite[\S\S1.1 and 4]{Campbell} also uses Giambelli to reduce
Kronecker coefficients to hook cases. Here we intersect the blocks of signed Young
permutation modules coming from all three diagrams.

In the term indexed by $\sigma\in S_d$, select $e_{k_i}$ from
the expansion of $s_{(p_i\mid q_{\sigma(i)})}$ in row $i$.
The accompanying complete symmetric function has degree
$p_i+q_{\sigma(i)}+1-k_i$. Thus the degrees of the complete and
elementary symmetric functions are $R_{2i-1}$ and $R_{2i}$,
respectively, in \eqref{eq:list}.
The determinant sign and the $d$ hook signs multiply to
$\varepsilon_R$. Consequently
\begin{equation}\label{eq:schur}
   s_\lambda=\sum_R\varepsilon_R\prod_{i=1}^d h_{R_{2i-1}}e_{R_{2i}} .
\end{equation}
Let $X_R$ denote the signed Young permutation module in which odd
blocks carry trivial characters and even blocks carry signs. Explicitly,
\[
 X_R=\Ind_{S_R}^{S_n}\bigl(
 \one_{R_1}\boxtimes\sgn_{R_2}\boxtimes\cdots\boxtimes
 \one_{R_{2d-1}}\boxtimes\sgn_{R_{2d}}\bigr).
\]
Here $\one_m$ and $\sgn_m$ are the trivial and sign characters of
$S_m$, respectively, and both are trivial for $m=0$.
Under the Frobenius characteristic, \eqref{eq:schur}
expresses $S^\lambda$ as $\sum_R\varepsilon_R X_R$ in the character
ring. We sum over the choices in \eqref{eq:list}, retaining repetitions.
Use $S,\varepsilon_S$ for the analogous data from $\mu$ of rank $e$.

\subsection{Triple intersections}\label{sec:arrays}
Let $d,e,f$ be the ranks of $\lambda,\mu,\nu$. Since each permutation
is conjugate to its inverse, every complex Specht module is self-dual.
The identity $\Hom_{S_n}(U,V)\simeq(U^*\otimes V)^{S_n}$
\cite[Exercise~1.2]{FH} gives
\[
 g(\lambda,\mu,\nu)=
 \dim\bigl(S^\lambda\otimes S^\mu\otimes S^\nu\bigr)^{S_n}.
\]
Form the three lists $R,S,T$ independently by \eqref{eq:list}.
For an array $X=(x_{ij\ell})$ of size $2d\times2e\times2f$, prescribe
the plane sums
\[
 R_i=\sum_{j,\ell}x_{ij\ell},\qquad
 S_j=\sum_{i,\ell}x_{ij\ell},\qquad
 T_\ell=\sum_{i,j}x_{ij\ell}.
\]
These are the one-dimensional margins \cite[p.~8 and \S5.2.1]{Onn}.
We call a cell a \emph{sign cell} if an odd number of $i,j,\ell$
are even. Denote the set of sign cells by $\mathcal B$.
Exactly $4def$ of the $8def$ cells belong to $\mathcal B$.

\begin{prop}[Signed array formula]\label{prop:arrays}
Let $N(R,S,T)$ be the number of nonnegative integer arrays with the
specified margins and with $x_v\le1$ for every $v\in\mathcal B$. Then
\begin{equation}\label{eq:arrays}
 g(\lambda,\mu,\nu)=
 \sum_{R,S,T}\varepsilon_R\varepsilon_S\varepsilon_T N(R,S,T).
\end{equation}
\end{prop}

\begin{proof}
Expand all three characters by \eqref{eq:schur}. The basis lines
of $X_R\otimes X_S\otimes X_T$ are indexed by triples of ordered
set partitions of the prescribed block sizes. Two triples are in
the same $S_n$-orbit exactly when their triple intersection sizes
agree. Thus each array specifies one orbit.

The stabilizer of a representative is $\prod_v S_{x_v}$. On the
basis line its factor at $v=(i,j,\ell)$ acts by the sign character
raised to the number of even indices. This is trivial for every
ordinary cell and is trivial at a sign cell exactly when $x_v\le1$.
As in Section~\ref{sec:mackey}, Frobenius reciprocity gives one
invariant for each allowed orbit. Restoring the three expansion
signs gives \eqref{eq:arrays}.
\end{proof}

\subsection{Eliminating the lists of margins}\label{sec:paired}
There may be many choices of the even entries in \eqref{eq:list}.
We include these choices in the count. Fix only the three
permutations $\sigma,\tau,\pi$. On the first axis put
$U_i=p_i+q_{\sigma(i)}+1$ and $V_i=q_{\sigma(i)}$ and require
\begin{equation}\label{eq:paired}
 \sum_{j,\ell}(x_{2i-1,j,\ell}+x_{2i,j,\ell})=U_i,
 \qquad
 \sum_{j,\ell}x_{2i,j,\ell}+s_i=V_i.
\end{equation}
Here $s_i$ is a nonnegative integer slack variable. Use the same
pair of equations on each of the other axes, with their own
coordinates and permutations. A solution recovers $k_i$ in
\eqref{eq:list} as the even plane sum, and the slack is uniquely
determined. Conversely every array with allowed margins gives
one such solution.

Write $Az=\mathbf b$ for the full system, including the slacks, and
let $\mathcal Z_{\sigma,\tau,\pi}$ be its nonnegative integer solutions with
$x_v\in\{0,1\}$ for $v\in\mathcal B$. Use $\Sigma_q$ for the sum of
all leg coordinates of the three diagrams.
\begin{lemma}\label{lem:signs}
For fixed permutations the joint contribution of the three lists to
\eqref{eq:arrays}, summed over all choices of their even entries, is
\begin{equation}\label{eq:signed}
 \sgn(\sigma)\sgn(\tau)\sgn(\pi)(-1)^{\Sigma_q}
 \sum_{z\in\mathcal Z_{\sigma,\tau,\pi}}
                   (-1)^{\sum_{v\in\mathcal B}x_v}.
\end{equation}
\end{lemma}
\begin{proof}
The variable part of the exponent in the product of the three signs
is, modulo two, the sum of all even plane sums. Each cell occurs
once for each of its even indices. Thus only sign cells contribute
to this parity. Slacks carry no sign.
\end{proof}

\paragraph{Two ways to count for fixed ranks.}
For comparison with Panova's survey, fix the sign cells as well as
the permutations. Among the $4def$ other cells, enumerate all except
$x_{111}$ and
\[
 x_{2i-1,1,1}\ (2\le i\le d),\quad
 x_{1,2j-1,1}\ (2\le j\le e),\quad
 x_{1,1,2\ell-1}\ (2\le\ell\le f).
\]
The paired totals in \eqref{eq:paired} determine the displayed
entries individually. The total $n$ determines $x_{111}$.
Thus before testing the remaining constraints and computing the
slacks we have at most
\[
 d!e!f!\,2^{4def}(n+1)^{4def-d-e-f+2}
\]
candidates, each requiring $O_{d,e,f}(L)$ bit operations. Here the
subscripts indicate that the implicit constant may depend on the
three ranks. For fixed $k\ge\max(d,e,f)$ this recovers the time
bound in \cite[Prop.~5.18]{Survey}. For $f=1$ the power of $n+1$
already agrees with the one in Theorem~\ref{thm:algorithm}.

Alternatively, after the sign cells have been fixed, the remaining
solutions are lattice points in a bounded polytope of fixed dimension.
Barvinok's theorem \cite[\S1]{Barvinok} gives polynomial time in $L$
for each of the $d!e!f!\,2^{4def}$ counts when the ranks are fixed.
To control the dependence on the ranks we must also avoid enumerating
the sign patterns. In \eqref{eq:signed} each sign cell contributes
just one binary choice with weights $1$ and $-1$.

\section{Computing with binary carries}\label{sec:carry}

We prove Theorem~\ref{thm:main}. We first compute the signed count in
\eqref{eq:signed} for a fixed triple of permutations. The same
calculation can be performed in two orders, one using only additions
and subtractions of counts and the other using products of integer
matrices. For the hook list we share the first calculation across
different right-hand sides.

\subsection{Reading one digit}\label{sec:onebit}
Representing solutions of linear systems by finite automata goes back
to work described by Wolper and Boigelot \cite[\S3.1, Fig.~2]{WB}
and Haase \cite[\S2.2]{Haase}. For counting accepted paths see
Boigelot and Latour \cite[\S4.2]{BL}. Our calculation is closely
related to the binary expansion used by Dadush et al.\
\cite[\S2, Lemma~2.2]{Dadush} to count nonnegative solutions of
a system with a nonnegative coefficient matrix. Here a subset
of the variables is binary and contributes a sign. We account
for all of them in the first digit.

Write $m$ for the number of equations of $Az=\mathbf b$ and $N$ for
the number of variables including the slacks. By \eqref{eq:paired},
\[
 m=2(d+e+f)\le6k,\qquad N=8def+d+e+f\le8k^3+3k.
\]
The matrix has entries in $\{0,1\}$ and row sums at most
$D=8k^2$. Indeed, a paired sum involves at most $8k^2$ entries,
and the even plane sum together with its slack uses at most $4k^2+1$.
Every variable in a solution is at most $n$. We thus use exactly $L$
binary places, padding with zeros.

\paragraph{What the table records.}
Let $\mathbf b_j$ denote the vector of bits at position $j$ of the
right-hand side, numbering positions from zero. Write $z^{<j}$
for an assignment of the lowest $j$ bits of each variable. In a sign
cell every position except zero must be zero. Start with
$C_0(0)=1$ and all other entries zero. At depth $j$ let $C_j(c)$
be the signed count of assignments satisfying
\begin{equation}\label{eq:inv}
 A z^{<j}=(\mathbf b\bmod 2^j)+2^j c .
\end{equation}
Here remainders are taken coordinatewise. The weight of an assignment
is $(-1)^{\sum_{v\in\mathcal B}z^{<j}_v}$.
We count all assignments satisfying \eqref{eq:inv}, including any
that will fail at a higher digit.

Each coordinate of the carry $c$ lies in $\{0,\ldots,D-1\}$.
Indeed, a nonnegative integer with the required residue modulo $2^j$
is at least that residue, and each left-hand side is at most
$D(2^j-1)$. For a vector $y$ of bits in position $j$ the condition
at the next depth is
\begin{equation}\label{eq:step}
                  c+Ay=\mathbf b_j+2c'.
\end{equation}
This follows on substituting $z^{<j+1}=z^{<j}+2^j y$ in
\eqref{eq:inv}. The earlier assignment enters this test only through
$c$. In particular signed contributions to the same carry can safely
be combined, even if they cancel.

\paragraph{Updating the table.}
Enumerating all possible vectors $y$ in \eqref{eq:step} would cost
up to $2^N$ trials per state. Instead let $W=C_j$ and consider one
column $A_v$ of $A$ at a time. Skip the columns for sign cells when
$j>0$. For each column that is processed, replace the table by
\begin{equation}\label{eq:column}
 W_{\rm new}(w)=W(w)+\epsilon_v W(w-A_v),
 \qquad
 \epsilon_v=
 \begin{cases}
  -1 & v\in\mathcal B,\\
   1 & \text{otherwise}.
 \end{cases}
\end{equation}
Missing entries have value zero. The two terms correspond to $y_v=0$
and $y_v=1$. In particular the negative weight occurs only at the
lowest digit of a sign cell. After the last column, set
\begin{equation}\label{eq:halve}
                   C_{j+1}(c')=W(2c'+\mathbf b_j).
\end{equation}
Equations \eqref{eq:step}--\eqref{eq:halve} prove the invariant by
induction. Since every entry of $\mathbf b$ is less than $2^L$, the
desired signed count is $C_L(0)$. Multiply by the constant sign in
\eqref{eq:signed} and sum over $\sigma,\tau,\pi$.

\paragraph{Example.}
Consider just the equation $x+y=5$, where $x\ge0$ and $y\in\{0,1\}$
has weight $(-1)^y$. At the lowest bit the two columns give weights
$1,0,-1$ at sums $0,1,2$. Only the middle sum has the required
parity, so $C_1$ vanishes. Indeed the solutions $(5,0)$ and $(4,1)$
cancel. They have the same higher bits and the same outgoing carry.
This cancellation takes place before any of the higher digits are read.

\subsection{One coefficient}\label{sec:single}
\begin{proof}[Proof of Theorem~\ref{thm:main}\textup{(i)}]
During a digit update each coordinate of $w$ is bounded by
$(D-1)+D$. Thus even the temporary table has at most
\[
                      (2D)^m\le (16k^2)^{6k}
\]
entries. Each count is a signed sum over at most $2^{NL}$ partial
assignments. Including the final sum over the permutation triples,
\[
  NL+O(1+\log_2(d!e!f!))=O(k^3L)
\]
bits suffice per integer. In particular cancellation does not require
computations on integers with exponentially many bits.

For each digit there are at most $N$ column updates and one parity
test per table entry. A lexicographic scan with a shifted copy
implements \eqref{eq:column} by additions and subtractions, and
\eqref{eq:halve} by keeping one parity class. The index operations
cost a factor polynomial in $k$. For each permutation triple we
arrange the right-hand sides in digit order in $O(\mathrm{poly}(k)L)$
bit operations. The total bit cost is at most
\begin{equation}\label{eq:cost}
 O\bigl(d!e!f!\,(16k^2)^{6k}\,\mathrm{poly}(k)\,L^2\bigr)
       =\K L^2 .
\end{equation}
Here and below we use $d!e!f!\le(k!)^3\le k^{3k}$.

\medskip
\noindent\emph{Balanced products.}
Every digit update is linear on the table of signed counts. Regard
$C_j$ as a column vector indexed by the $D^m$ possible carries.
Let $M_j$ be the integer matrix taking $C_j$ to $C_{j+1}$.
Its columns are obtained by applying the update to each unit vector.
This takes $\K$ bit operations per digit, since the entries of a
single transition have absolute value at most $2^N$.
With $\mathbf e_0$ the unit vector at carry zero, we need
\begin{equation}\label{eq:tree}
            C_L(0)=\mathbf e_0^{\mathsf T} M_{L-1}\cdots M_0\mathbf e_0 .
\end{equation}
Each entry of a product of $t$ consecutive matrices is a signed sum
over at most $2^{Nt}$ assignments. Given the entering carry, the
chosen bits determine every intermediate carry by \eqref{eq:step}.
Hence these entries have $O(Nt+1)$ bits.

Multiply consecutive blocks in a balanced binary tree, padding with
identity matrices up to the next power of two. At block length $t$
there are $O(L/t)$ matrix products. The cost of multiplying two
$s$-bit integers is $O(s\log(s+1))$ by Harvey and van der Hoeven
\cite{HvH}. Ordinary matrix multiplication at this level therefore
costs at most
\[
 O\bigl((L/t)\,D^{3m}\,Nt\log(Nt+1)\bigr)
       \le \K L\log(t+1)
\]
bit operations. The same estimate covers additions and sequential
scans of the matrices, with polynomial factors in the matrix order
absorbed into $\K$. Summing over the dyadic block lengths and all
permutation triples gives $\K L\log^2(L+1)$.
\end{proof}

\subsection{An entire list of hooks}\label{sec:hooklist}
\begin{proof}[Proof of Theorem~\ref{thm:main}\textup{(ii)}]
For $\nu=\HH a$ the last axis has rank one. Its two equations in
\eqref{eq:paired} have right-hand sides
\[
                 (n-1-a)+a+1=n,\qquad a .
\]
Only the last coordinate of $\mathbf b$ depends on $a$. Apart from
the final factor $(-1)^a$ in the constant sign, the whole dependence
on the hook is thus confined to a single equation.

For each $j$ keep one table for each residue $u$ of $a$ modulo $2^j$.
By \eqref{eq:inv} all leg lengths in that class have the same table.
Apply \eqref{eq:column} just once to it. In \eqref{eq:halve} the last
parity bit can be zero or one. Using the two values gives the tables
for $u$ and $u+2^j$ modulo $2^{j+1}$. For instance, after two digits
the table for $u=1$ serves leg lengths $1,5,9,\ldots$.
At depth $L$ discard indices $a\ge n$, take the entries at carry zero
and restore the signs, including $(-1)^a$.

There are only $\sum_{j=0}^{L-1}2^j=2^L-1<2n$ tables to update per
permutation pair. Each update costs $\K L$ bit operations by the
same bounds as in \eqref{eq:cost}. To keep the lists in increasing
order on sequential storage, write the two children into separate
streams in order of $u$, then concatenate the streams for bits zero
and one. The final sums over the $d!e!$ permutation pairs also fit
within $\K nL$ bit operations.
\end{proof}

\paragraph{Computational and formalisation checks.}
We compared the digit recurrence and the shared calculation for hooks
with character inner products computed by the Murnaghan--Nakayama rule
\cite[Thm.~2.4.7]{JK}. Through size seven they agreed on all $1\,100$
unordered triples and all $1\,461$ hook values for unordered pairs.
The balanced products agreed on all $134$ unordered triples through
size five and on four larger examples. For $\rho=(2s,s)$ we also
checked the formula in Section~\ref{sec:context} at $s=2^{128}+3$
by balanced products and at $s=2^{1000}+3$ by the digit recurrence.
The latter gave $g(\rho,\rho,\rho)=2^{999}+2$. The programs use exact
integer arithmetic and test the identities independently of the
asymptotic multiplication bound.\\
We created a based on TauCeti Lean library \cite{tauceti}
formalisation of the proof.\\
All the relevant code and data may be found in the 
\href{https://github.com/dimpase/hooks/tree/tau-ceti}{GitHub repository}.

\section{Consequences of the array formula}\label{sec:families}
\subsection{The rank of a constituent}
The two input ranks alone limit the rank of any constituent.
\begin{cor}\label{cor:rank}
If $g(\lambda,\mu,\nu)>0$, then $d(\nu)\le 2de$. Thus for two double
hooks an array of size at most $4\times4\times16$ suffices for every
nonzero coefficient, regardless of the third partition.
\end{cor}

\begin{proof}
This is a special case of the Berele--Regev hook theorem
\cite{BR}, in the form recorded in \cite[Thm.~1.2]{Berele}.
Here it also follows from the two-list expansion. A constituent must
appear in at least one of the induced modules indexed by an
intersection matrix. There are $2de$ trivial cells and $2de$ sign
cells. By Pieri we may first add the horizontal strips, producing
at most $2de$ rows. Each of the remaining vertical strips adds at
most one box to any lower row. Thus $\nu_{2de+1}\le2de$.
\end{proof}

\subsection{Simultaneous growth of rows and columns}
Write $\lambda+\alpha$ for componentwise addition and $t\alpha$
for multiplication of the parts by $t$. The multiset union
$\lambda\cup\alpha$ retains repeated parts and satisfies
$(\lambda\cup\alpha)'=\lambda'+\alpha'$ \cite[I, (1.8)]{Macdonald}.

\begin{conj}[Pak and Panova {\cite[\S6.3]{PP}}]\label{conj:pp}
Let $\lambda,\mu,\nu$ be partitions of the same size, and let
$\alpha,\beta,\gamma$ and $\zeta,\xi,\eta$ be two further triples of
partitions, of equal sizes within each triple. Suppose that
$g(\alpha,\beta,\gamma)\ge1$ and $g(\zeta,\xi,\eta)\ge1$. Then
\begin{equation}\label{eq:family}
 B(t)=g\bigl((\lambda+t\alpha)\cup(t\zeta)',\
             (\mu+t\beta)\cup(t\xi)',\
             (\nu+t\gamma)\cup(t\eta)'\bigr)
\end{equation}
is eventually a quasipolynomial in the nonnegative integer $t$.
In other words, there are $T\ge0$, $p\ge1$ and polynomials
$P_0,\ldots,P_{p-1}\in\mathbb Q[t]$ such that $B(t)=P_i(t)$
whenever $t\ge T$ and $t\equiv i\pmod p$.
\end{conj}

For example, when $\lambda,\mu,\nu$ are nonempty and all six
directions are $(1)$, each diagram gains $t$ boxes in its first row
and $t$ in its first column. Briand, Rattan and Rosas
\cite[Cor.~5.9]{BRR} prove eventual constancy in this case.

\begin{theorem}\label{thm:pp}
The function $B(t)$ in \eqref{eq:family} is eventually quasipolynomial
even if the two positivity assumptions in Conjecture~\ref{conj:pp}
are omitted.
\end{theorem}

\begin{proof}
Use the conventions $d(\varnothing)=0$ and
$g(\varnothing,\varnothing,\varnothing)=1$. We may assume that
the common size in \eqref{eq:family} is eventually positive.
Consider $\rho(t)=(\lambda+t\alpha)\cup(t\zeta)'$ and put
$h=\max\{\ell(\lambda),\ell(\alpha),\ell(\zeta)\}$.
Only $\lambda+t\alpha$ in this union can supply a row of length
greater than $h$, and it has at most $h$ rows. Thus $d(\rho(t))\le h$.
For $1\le i\le h$ and $t\ge h$,
\[
 \rho_i(t)=\max\{\lambda_i+t\alpha_i,\ell(\zeta)\},\qquad
 \rho'_i(t)=\#\{j:\lambda_j+t\alpha_j\ge i\}+t\zeta_i .
\]
Indeed, if $\zeta$ is nonempty then the first $h$ rows of $(t\zeta)'$
all have length $\ell(\zeta)$. The second formula counts rows of
length at least $i$. The maximum eventually selects an affine function
of $t$ and the cardinality eventually stops changing. It follows that
the Durfee rank stabilizes and every Frobenius coordinate is eventually
affine in $t$. The same holds for the two other arguments.

Now fix the permutations and the binary values of all sign cells
in \eqref{eq:signed}. For all sufficiently large $t$ the
constraints \eqref{eq:paired} on the remaining entries have a fixed
coefficient matrix and affine right sides. Thus the constraints are
linear in the entries and $t$ jointly. Each $t$ gives only finitely
many solutions. By Woods's theorem on Presburger counting functions
\cite[Defs.~1.6, 1.9 and Thm.~1.10]{Woods}, their number is piecewise
quasipolynomial.
On a single parameter ray the finite polyhedral subdivision has
just one unbounded interval, so the count is eventually
quasipolynomial. The sign in \eqref{eq:signed} now depends on $t$
only through the parity of a sum of affine coordinates. Multiplying
by this periodic sign and taking the finite sum proves the claim.
\end{proof}

\section{The hook polynomial}\label{sec:finite}
For a hook in the third position we can use exterior powers of the
standard representation. This replaces a three-dimensional array by
the intersection matrix of two ordered set partitions and gives
a direct interpretation of the binomial coefficient in
\eqref{eq:finite}.

\subsection{Reading the hook from a matrix}\label{sec:stats}
\begin{proof}[Proof of Theorem~\ref{thm:algorithm}]
Let $P_n=\C^n$ be the permutation representation and let
$V_n=\{x\in P_n:\sum x_i=0\}$ be the standard representation.
We use $P_n=\one\oplus V_n$ and $\bigwedge^a V_n\simeq S^{\HH a}$
\cite[Prop.~3.12 and Exercise~4.6]{FH}. For brevity put
$G_a=g(\lambda,\mu,\HH a)$. Taking exterior powers gives
\begin{equation}\label{eq:wedge}
 \sum_{j=0}^n t^j\dim\Hom_{S_n}
   \left(\bigwedge\nolimits^j P_n,S^\lambda\otimes S^\mu\right)
       =(1+t)\sum_{a=0}^{n-1}G_a t^a.
\end{equation}
For $X_R\otimes X_S$ use the decomposition of
Section~\ref{sec:mackey}. On the stabilizer for $M$, $P_n$ is a
direct sum of the permutation representations $P_{m_{ij}}$ of
the occupied cells. Exterior powers of a direct sum multiply as
graded characters. For $m\ge1$ the multiplicity polynomials of the
trivial and sign characters in $\bigwedge^\bullet P_m$ are
$1+t$ and $t^{m-1}(1+t)$, respectively. This follows from the same
decomposition $P_m=\one\oplus V_m$ and includes $m=1$.

The product character is the sign on cells of opposite index
parities and is trivial on the others. The two characters agree
on singletons. Thus every occupied cell contributes $1+t$, with
an extra factor $t^{m_{ij}-1}$ at each occupied cell of opposite
index parities. This explains both statistics in Theorem~\ref{thm:algorithm}.
By Frobenius reciprocity the contribution of $M$ to the left of
\eqref{eq:wedge}, before the signs of the two lists, is
$t^{w(M)}(1+t)^{h(M)}$. Dividing by $1+t$ and restoring the signs gives
\[
 \sum_{a=0}^{n-1} G_a t^a
 =\sum_{R,S}\varepsilon_R\varepsilon_S
   \sum_{M\in\mathcal M(R,S)} t^{w(M)}(1+t)^{h(M)-1}.
\]
Taking the coefficient of $t^a$ proves \eqref{eq:finite}.

There are at most $d!(n+1)^d$ choices for $R$ and $e!(n+1)^e$
for $S$. With the margins fixed, enumerate the upper left
$(2d-1)\times(2e-1)$ submatrix with entries in $\{0,\ldots,n\}$.
Complete the last row and column by subtraction and discard negative
completions. The exponent is $d+e+(2d-1)(2e-1)=4de-d-e+1$.
Since $1\le h(M)\le4de$, the asserted bound on a summand follows
from the binomial theorem.

\end{proof}

\subsection{Summing the matrices by rows}\label{sec:rowdp}
One can also evaluate \eqref{eq:finite} by keeping only the column
sums of a partial matrix and its degree in $t$. We give the
recurrence because it uses just the two cell types in the formula
and provides an independent check on the hook list.

\begin{prop}\label{prop:rowdp}
Let $h=\min(d,e)$. The polynomial $G_{\lambda,\mu}(t)$ can be
computed with $O(d!e!\,de\,(n+1)^{2h+1})$ additions and subtractions
on integers with $O(deL)$ bits.
\end{prop}
\begin{proof}
Assume $e\le d$, interchanging $\lambda$ and $\mu$ if necessary.
Fix the permutations $\sigma,\tau$ in the two lists, leaving their
even entries free. Write $(p'_j\mid q'_j)_{j=1}^e$ for the Frobenius
coordinates of $\mu$. The part of $\varepsilon_R\varepsilon_S$
independent of the entries is
\[
 \sgn(\sigma)\sgn(\tau)(-1)^{\sum_i q_i+\sum_j q'_j}.
\]
The remaining sign is $(-1)^{\sum_{i\not\equiv j\pmod 2}m_{ij}}$.
Indeed, the even rows and even columns count each entry of opposite
index parities once and all other entries zero or twice.

We compute $(1+t)G_{\lambda,\mu}(t)$, so each occupied cell contributes
one factor $1+t$. Start with the constant $1$ and use a variable
$x_j$ to record the running sum in column $j$. For cell $(i,j)$,
writing $x=x_j$, multiply by
\[
 \begin{cases}
  \displaystyle 1+(1+t)\sum_{m\ge1}x^m=\frac{1+tx}{1-x},
      & i\equiv j\pmod 2,\\[6pt]
  \displaystyle 1+(1+t)\sum_{m\ge1}(-x)^m t^{m-1}=\frac{1-x}{1+tx},
      & i\not\equiv j\pmod 2 .
 \end{cases}
\]
Thus the coefficient of $x_1^{c_1}\cdots x_{2e}^{c_{2e}}t^a$ collects
the signed contributions of all partial matrices with the same column
sums and degree in $t$. We may discard terms of total $x$-degree
greater than $n$ or $t$-degree greater than $n$ at any stage.

Process the row pairs in order, taking row $2i$ before row $2i-1$.
Put $L_0=0$ and $L_i=\sum_{h=1}^i(p_h+q_{\sigma(h)}+1)$.
Writing $C=\sum_j c_j$, retain after row $2i$ only terms with
$L_{i-1}\le C\le L_{i-1}+q_{\sigma(i)}$, and after row $2i-1$ only
terms with $C=L_i$. These tests impose exactly \eqref{eq:list} since
the preceding pairs have total $L_{i-1}$. Finally retain only
\[
 c_{2j}\le q'_{\tau(j)},\qquad
 c_{2j-1}+c_{2j}=p'_j+q'_{\tau(j)}+1\qquad(1\le j\le e).
\]
Set all $x_j=1$, restore the constant sign and sum over $\sigma,\tau$.
Division by $1+t$ now gives the desired polynomial.

There are at most $(n+1)^{2e+1}$ coefficients at each stage. If
$U,V$ denote the series before and after a cell, respectively, then
\[
       V=U+txU+xV\qquad\text{or}\qquad V=U-xU-txV .
\]
A lexicographic scan of the exponent vectors visits each required
coefficient of $V$ before it is used. The shifts take at most two
additions or subtractions per coefficient. Each coefficient is bounded
in absolute value by $d!e!\,2^{4de}(n+1)^{4de}$, by counting partial
matrices and their cell factors. Thus $O(deL)$ bits suffice,
since $\log_2(d!e!)\le (d+e)L\le2deL$. There are $4de$ cells for
each of $d!e!$ permutation pairs, and the final division takes $n$
subtractions.
\end{proof}

\section{Removing boxes and counting flows}\label{sec:flows}

For the rest of the main text fix $\lambda,\mu\vdash n$ and write
$G_j=g(\lambda,\mu,\HH j)$, with $G_{-1}=0$. In this section $0\le j<n$.
In the signed sum \eqref{eq:finite} it is difficult to estimate
the cancellation. We now find a positive formula under a separation
condition on the two diagrams.

\subsection{Two consecutive hooks}
Consider the restriction to $S_{n-j}\times S_j$. We start from Blasiak's identity
\cite[Prop.~3.1, (A) and (C)]{Blasiak}, written below in skew Schur
functions. We include the proof to explain the transpose in the second
factor. Pairing consecutive coefficients amounts to multiplying
their generating polynomial by $1+t$. Dividing by this factor
recovers the individual multiplicities.

\begin{lemma}\label{lem:restriction}
For $0\le j<n$,
\begin{align}
 G_j+G_{j-1}
 &=\sum_{\substack{\alpha\subseteq\lambda\cap\mu\\|\alpha|=n-j}}
       \ip{s_{\lambda/\alpha}}{s_{\mu'/\alpha'}} \label{eq:rest}\\
 &=\sum_{\alpha\vdash n-j}\sum_{\beta\vdash j}
       c^\lambda_{\alpha\beta}\,c^\mu_{\alpha\beta'} . \notag
\end{align}
\end{lemma}
\begin{proof}
The wedges of $j$ distinct coordinate vectors in $P_n$ are indexed,
up to sign, by $j$-subsets. The stabilizer of such a subset acts on
the corresponding line by the sign on $S_j$. Hence
\[
 \bigwedge\nolimits^j P_n\simeq
 \Ind_{S_{n-j}\times S_j}^{S_n}(\one\boxtimes\sgn).
\]
Taking the character inner product with $S^\lambda\otimes S^\mu$
gives $G_j+G_{j-1}$ by \eqref{eq:wedge}. In the two restrictions,
the trivial character on $S_{n-j}$ pairs equal indices $\alpha$, and
the sign character on $S_j$ pairs $\beta$ with $\beta'$. This gives
the second sum. The identity
$c^\mu_{\alpha\beta'}=c^{\mu'}_{\alpha'\beta}$ gives the first.
\end{proof}

\subsection{The generating function}\label{sec:product}
Suppose that both diagrams have rank $r$, and let
$\Delta=u(\lambda)-u(\mu)\in\Z^{2r}$, using \eqref{eq:lengths}.
Call $1,\ldots,r$ row indices and $r+1,\ldots,2r$ column indices.
Write $i\sim k$ if both are of the same kind. For indeterminates
$x_1,\ldots,x_{2r}$ put $x^\Delta=\prod_i x_i^{\Delta_i}$ and define
\begin{equation}\label{eq:product}
 \Phi_r(t,x)=(1+t)^{2r-1}
 \prod_{\substack{i\sim k\\ i\ne k}}\left(1+t\,\frac{x_i}{x_k}\right)
 \prod_{i\not\sim k}\left(1-t\,\frac{x_i}{x_k}\right)^{-1}.
\end{equation}
Both products are over ordered pairs. Expand in nonnegative powers
of $t$, with Laurent polynomials in $x$ as coefficients. The notation
$[t^jx^\Delta]$ extracts the coefficient of the indicated monomial.

\begin{prop}\label{prop:weights}
If $K(\lambda),K(\mu)\ge a$, then for every $0\le j\le a$,
\begin{equation}\label{eq:weights}
        G_j=[t^jx^\Delta]\,\Phi_r(t,x).
\end{equation}
When $\lambda=\mu$ it suffices that $2K(\lambda)\ge a$.
\end{prop}
\begin{proof}[Proof for separated diagrams]
First suppose that all gaps are at least $a$. Removing $j\le a$
boxes to leave a diagram $\alpha$ cannot reach the square. Reaching
its bottom right box alone would require removing that box and the
entire extension of its row. The removals are therefore terminal
segments of the $r$ rows to the right and the $r$ columns below.
Every list of $2r$ nonnegative lengths summing to $j$ is allowed,
since no length exceeds the corresponding gap. No two of the
segments share a row or column. Thus the skew Schur function is a
product of $h$'s for row segments and $e$'s for column segments
\cite[I, (5.7) and \S5, Ex.~1]{Macdonald}.

Write $l$ and $l'$ for the lengths removed from $\lambda$ and $\mu$.
The two remaining diagrams coincide exactly when
$u(\lambda)-l=u(\mu)-l'$, or $l-l'=\Delta$.
In \eqref{eq:rest} the second skew diagram is transposed, interchanging
$h$ and $e$. Applying \eqref{eq:cap} gives a matrix $M$ with margins
$l,l'$ in which $m_{ik}\le1$ for $i\sim k$ and the other entries are
unrestricted. An entry $m_{ik}$ contributes $(t x_i/x_k)^{m_{ik}}$.
Its exponent of $t$ counts removed boxes, while the exponent of
$x_i$ in the whole product is row sum minus column sum at $i$.

Each diagonal entry contributes $1+t$. Consequently the resulting
series for $G_j+G_{j-1}$, through degree $a$, is the coefficient
of $x^\Delta$ in $(1+t)\Phi_r$. Dividing by $1+t$ proves
\eqref{eq:weights} in this range.
\end{proof}

\begin{lemma}\label{lem:half}
Suppose $j\ge1$. If
$\ip{s_{\lambda/\alpha}}{s_{\lambda'/\alpha'}}>0$, then every row
and column of the removed diagram has at most $\lceil j/2\rceil$
boxes, where $j=|\lambda/\alpha|$.
The same bound holds for every margin of a matrix counted by
$[t^jx^0](1+t)\Phi_r$.
\end{lemma}

\begin{proof}
There must exist $\beta\vdash j$ with
$c^\lambda_{\alpha\beta}c^\lambda_{\alpha\beta'}>0$.
Since $s_\beta$ occurs in $\prod_{i=1}^{\beta_1} e_{\beta'_i}$
by adding its columns, Pieri implies that $\lambda/\alpha$ can
be built from $\beta_1$ vertical strips. Using $\beta'$ instead
gives $\ell(\beta)$ such strips. Each row has length at most the
smaller of these two numbers, and transposition gives the same
bound for each column. The first row and first column of $\beta$
contain $\beta_1+\ell(\beta)-1\le j$ boxes between them, so the
smaller number is at most $\lceil j/2\rceil$.

For a matrix contributing to $x^0$ the $i$th row and column have
a common sum $l_i$. Counting their union gives
$2l_i-m_{ii}\le j$, and $m_{ii}\le1$.
\end{proof}

\begin{proof}[Completion of the proof of Proposition~\ref{prop:weights}]
Take $\mu=\lambda$ and $j\le2K(\lambda)$. For $j=0$ both sides are
one. Otherwise Lemma~\ref{lem:half} bounds each removed row and
column by $K(\lambda)$. Thus the square is intact and all segments
are disjoint in rows and columns. Conversely every matrix which
contributes has margins at most $K(\lambda)$, so it gives a valid
removal. This proves equality before division by $1+t$ through the
required degree and hence also afterwards.
\end{proof}

\section{The order of the maximum}\label{sec:order}

\subsection{Separating the ends}
We use Manivel's semigroup inequality
\cite[proof of Thm.~1]{Manivel}, also recorded in
\cite[Remark~5]{PPsem}. If $g(\alpha,\beta,\gamma)>0$, then
\begin{equation}\label{eq:semi}
 g(\lambda+\alpha,\mu+\beta,\nu+\gamma)\ge g(\lambda,\mu,\nu).
\end{equation}
In particular $g(\eta,\eta,(|\eta|))=1$ for any partition $\eta$.
Adding $\eta$ to both diagrams can therefore only increase the
multiplicity if we also extend the first row of the hook by $|\eta|$.
Conjugating both diagrams before and after the addition gives the
corresponding operation on columns.

\begin{lemma}\label{lem:enlarge}
For fixed $a,r$ one can simultaneously enlarge any two partitions
of Durfee rank at most $r$ to partitions of rank $r$ with all gaps
at least $a$, without decreasing $G_a$. The enlargement is injective
on individual partitions.
\end{lemma}

\begin{proof}
Put $L=a+r$ and add $\eta=(rL,(r-1)L,\ldots,L)$ to both diagrams.
Each now contains an $r\times r$ square and has $(r+1)$st row
of length at most $r$. The top $r$ rows have successive differences
at least $L$ and extend at least $a$ boxes past the square.
Next conjugate both diagrams, add the same $\eta$ and conjugate
back. This extends only the first $r$ columns below the square,
leaving the top $r$ rows unchanged. Both operations lengthen only
the arm of the hook. Each addition and each conjugation is injective.
\end{proof}

\subsection{Counting the free entries}
\begin{proof}[Proof of Theorem~\ref{thm:max}]
By the sign symmetry we may assume $a=b$. For the upper bound apply
Lemma~\ref{lem:enlarge} and Proposition~\ref{prop:weights}.
Fix a choice of terms from the numerator of \eqref{eq:product}.
There are only a bounded number of choices for fixed $r$.
The $2r^2$ remaining variables are nonnegative flows in both
directions along the edges of the complete bipartite graph $K_{r,r}$.
Prescribing the exponent of $x$ fixes the excess (outflow minus
inflow) at each vertex. These equations have rank $2r-1$. Indeed,
in any linear dependence the coefficients at the two ends of each
edge must agree. Connectivity forces them all to be equal, and the
sum of all excesses is zero. Prescribing the degree in $t$ gives one
more independent equation. Indeed, adding one unit in each direction
along an edge leaves all excesses unchanged and increases the total
by two.

It follows that there are
\[
              D=2r^2-(2r-1)-1=2r(r-1)
\]
free entries. Choose a set of pivot columns in the constraint matrix.
After the other $D$ entries have been chosen in $\{0,\ldots,b\}$,
the pivot entries are uniquely determined, if a solution exists.
This gives the upper bound.

For the lower bound first work at a leg $s$ and a convenient size.
Take the self-conjugate partition with square of side $r$ and both
lists in \eqref{eq:lengths} equal to $(rs,(r-1)s,\ldots,s)$.
Its size is $n_0=r^2+r(r+1)s$. Its square has $\Delta=0$.
Choose degree $\epsilon=s\bmod 2$ from $(1+t)^{2r-1}$ and no
other numerator terms. Give each directed edge
$\lfloor s/(2r^2)\rfloor$ units. The unallocated part of $s-\epsilon$
is nonnegative and even. Split it equally between the two directions
of one edge. This flow has zero excess at every vertex.

The simultaneous kernel of the excess and total equations has a
basis of $D$ integral vectors $w_i$ over $\mathbb Q$, by clearing
denominators. Add $\sum_i z_iw_i$ to our flow, with integer
$0\le z_i\le\delta_r s$, where
$\delta_r\sum_i\|w_i\|_\infty\le1/(4r^2)$ and $\delta_r>0$.
For all sufficiently large $s$ every entry stays nonnegative, and
independence gives at least a constant times $s^D$ distinct flows.

Finally let $s=\lfloor b/(2r(r+1))\rfloor$ for large $b$.
Then $s\le b$ and
\[
        n_0-s\le r^2+b/2\le b+1\le n-b .
\]
To increase the leg from $s$ to $b$, transpose the first partition
and the hook, lengthen all three first rows by $b-s$ using
\eqref{eq:semi}, and transpose the same two arguments back.
Next lengthen all three first rows by $n-b-(n_0-s)$. The resulting
hook is $(n-b,1^b)$ and both indexing partitions still have rank
$r$, since extending a first row or column preserves the rank.
This transfers the lower bound to the required $n,b$.
For the bounded remaining values of $b$, the pair $((n),\HH b)$
has multiplicity one, so a smaller positive $c_r$ suffices.
\end{proof}

\section{The largest weight for double hooks}\label{sec:exact}

We now prove the upper bound in Theorem~\ref{thm:four}. The issue
is to maximize $[t^jx^\Delta]\Phi_2$ over $\Delta$. A symmetry of the
series reduces infinitely many candidates to two, and summing flows on
a square distinguishes them.

\subsection{A character of three copies of the special linear group}
Every exponent $\Delta=(\delta_1,\delta_2,\delta_3,\delta_4)$ in
$\Phi_2$ has sum zero. We choose the following weight coordinates
for our series
\begin{equation}\label{eq:coord}
     (\delta_1-\delta_2,\ \delta_3-\delta_4,\ \delta_1+\delta_2).
\end{equation}
These three integers have the same parity. They determine $\Delta$,
since $\delta_3+\delta_4=-(\delta_1+\delta_2)$.

Let $U,V,W$ be the standard two-dimensional modules for the three
factors of $\SL_2(\C)^3$. A weight $(p,q,s)$ means that the three
diagonal matrices with entries $(z_i,z_i^{-1})$ act together by
$z_1^p z_2^q z_3^s$. For a weight $\tau=(p,q,s)$ denote this
monomial by $z^\tau$. A symmetric generator can be used any number
of times, giving the geometric series $(1-tz^\tau)^{-1}$. An exterior
generator can occur at most once, giving $1+tz^\tau$. These are the
one-variable factors for complete and elementary symmetric functions
\cite[I, (2.2) and (2.5)]{Macdonald}. In our coordinates
the eight unrestricted entries of \eqref{eq:product} have weights
$(\pm1,\pm1,\pm1)$ with all signs independent. The other weights
are $(\pm2,0,0)$, $(0,\pm2,0)$, and three copies of zero.
Consequently $\Phi_2$ is the graded character of
\begin{equation}\label{eq:module}
 \Sym^\bullet(U\otimes V\otimes W)\ \otimes\
 \bigwedge\nolimits^\bullet
   \bigl(\Sym^2U\oplus\Sym^2V\oplus\C\bigr)
\end{equation}
with total degree as the grading.

In an irreducible $\SL_2$-module $\Sym^k\C^2$ the weights are
$-k,-k+2,\ldots,k$, each once \cite[\S11.1, (11.8)]{FH}.
By complete reducibility \cite[Thm.~9.19]{FH}, we can decompose
each homogeneous component of \eqref{eq:module} for the first factor.
The two commuting factors act on the multiplicity spaces. Repeating
the decomposition gives a direct sum of external products of three
irreducibles. Every summand containing
a given even weight triple contains $(0,0,0)$, and every summand
containing an odd triple contains $(1,1,1)$. Thus it suffices to
compare these two weights.

In fact every nonzero even triple has strictly smaller multiplicity
than zero in each degree. Choose a nonzero coordinate, and call its
factor $U$ for the moment, permuting the names in the symmetric
algebra only. In
\[
  \bigwedge\nolimits^2 U\otimes\bigwedge\nolimits^2 V\otimes\Sym^2 W
       \ \subseteq\ \Sym^2(U\otimes V\otimes W)
\]
there is a nonzero vector $z$ of weight zero fixed by $\SL(U)$.
The inclusion holds because the two alternating signs cancel.
In degree $j$, use $z^{\lfloor j/2\rfloor}$ and, for odd $j$,
multiply by the exterior generator of the trivial summand $\C$.
This vector is nonzero since the symmetric algebra is a polynomial
ring. It supplies a zero weight in the $\SL(U)$-fixed subspace,
where the chosen nonzero coordinate cannot occur. Complete reducibility
gives the strict inequality.

\subsection{The two flow series}\label{sec:series}
Let $F_h(t)$ be the multiplicity series for $(h,h,h)$, $h=0,1$.
Under \eqref{eq:coord} the original excess vector is $(h,0,0,-h)$.
Arrange the four vertices clockwise as $R_1,C_2,R_2,C_1$, starting
at the upper left. Each side carries two unrestricted entries, one
in each direction. Each geometric diagonal carries two binary entries.
Orient the sides clockwise and the diagonals downwards. Let $q$ be
the signed difference on the left side and $u,v$ the differences
on $R_1R_2,C_2C_1$, respectively.
The four binary loops in the matrix give $(1+t)^4$ before division
by $1+t$, leaving the factor $(1+t)^3$ in \eqref{eq:product}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[>=Stealth,thick,ink]
\coordinate (A) at (0,2.2); \coordinate (B) at (3.5,2.2);
\coordinate (C) at (3.5,0); \coordinate (D) at (0,0);
\draw[->] (A) -- node[above] {$q+h-u$} (B);
\draw[->] (B) -- node[right] {$q-u-v$} (C);
\draw[->] (C) -- node[below] {$q-v$} (D);
\draw[->] (D) -- node[left] {$q$} (A);
\draw[->,teal] (A) -- node[below left,pos=.33] {$u$} (C);
\draw[->,teal] (B) -- node[below right,pos=.33] {$v$} (D);
\foreach \P in {A,B,C,D}\fill (\P) circle (2pt);
\node[above left] at (A) {$R_1\ (+h)$};
\node[above right] at (B) {$C_2\ (-h)$};
\node[below right] at (C) {$R_2$};
\node[below left] at (D) {$C_1$};
\end{tikzpicture}
\caption{Arrows specify positive directions for differences of opposite
entries. The two unmarked excesses are zero. The geometric diagonals
join distinct indices, whereas matrix diagonal entries would be loops.}
\label{fig:flow}
\end{figure}

A pair of binary entries with difference $i$
has generating polynomial $c_i$, where
\[
            c_{-1}=c_1=t,\qquad c_0=1+t^2 .
\]
With $q,u,v$ fixed, the excess equations force the three remaining
differences shown in Figure~\ref{fig:flow}. For instance,
at $R_1$ the outgoing differences must sum to $q+h$.
A pair of unrestricted entries with difference $i$ has series
$t^{|i|}/(1-t^2)$, since both entries can be increased together.
Therefore
\begin{align}
 F_h(t)&=\frac{(1+t)^3}{(1-t^2)^4}
   \sum_{u,v=-1}^{1}c_uc_v\sum_{q\in\Z}t^{k(q)},\label{eq:F}\\
 k(q)&=|q+h-u|+|q-u-v|+|q-v|+|q|.\notag
\end{align}

\phantomsection\label{def:Ph}Here are details of the finite calculation. Let $L$ and $R$ be the
minimum and maximum of $u-h,u+v,v,0$. Outside $[L,R]$ the exponent
increases by four at each step away from the interval. Thus
\[
 P_h(u,v):=(1-t^4)\sum_{q\in\Z} t^{k(q)}
   =(1-t^4)\sum_{q=L}^R t^{k(q)}+t^4(t^{k(L)}+t^{k(R)}).
\]
For example, $h=u=v=0$ gives $k(q)=4|q|$ and $P_0(0,0)=1+t^4$.

\Needspace{10\baselineskip}
\noindent With rows and columns in the order $-1,0,1$ the two matrices are
\[
 P_0=\begin{pmatrix} A&B&A\\ B&C&B\\ A&B&A\end{pmatrix},
 \qquad
 P_1=\begin{pmatrix} D&D&E\\ F&F&D\\ F&F&D\end{pmatrix},
\]
where
\[
 \begin{array}{lll}
 A=t^2+2t^4-t^6,& B=2t^2,& C=1+t^4,\\
 D=2t^3+t^5-t^7,& E=t^3+2t^5-t^9,& F=t+t^3.
 \end{array}
\]
Substituting $c=(t,1+t^2,t)^{\mathsf T}$ in \eqref{eq:F} gives
$F_h=(1+t)^3 c^{\mathsf T} P_h c/((1-t^2)^4(1-t^4))$. Simplifying,
\begin{align*}
 F_0(t)&=\frac4{(1-t)^5}-\frac8{(1-t)^4}+\frac3{(1-t)^3}
       +\frac5{(1-t)^2}-\frac7{2(1-t)}+\frac{1-t}{2(1+t^2)},\\
 F_1(t)&=\frac{t(1+t)(1-t+3t^2-t^3+t^4-t^5)}{(1-t)^5}.
\end{align*}
The first five terms of $F_0$ give a polynomial in $j$ on extracting
$[t^j]$, using $[t^j](1-t)^{-k}=\binom{j+k-1}{k-1}$.
The last term contributes the repeating sequence
$\tfrac12,-\tfrac12,-\tfrac12,\tfrac12$. Together these give
$[t^j]F_0=Q(j)$ in \eqref{eq:Q}. For $F_0-F_1$ the coefficients
in degrees $0,1,2$ are $1,2,4$. For $j\ge3$ they are
\[
       \frac{6j^2-22j+31+(-1)^{j(j+1)/2}}{2}>0.
\]
We have proved the following strict form of the weight bound.

\begin{prop}\label{prop:strict}
For $j\ge0$ one has $[t^jx^0]\Phi_2=Q(j)$, and
$[t^jx^\Delta]\Phi_2<Q(j)$ for every nonzero $\Delta$.
\end{prop}

After reducing to $a=b$, Lemma~\ref{lem:enlarge} and
Proposition~\ref{prop:strict} bound the hook multiplicity for any pair
of rank at most two by $Q(b)$. Moreover, equality forces the two enlarged diagrams to
have the same lists \eqref{eq:lengths}, hence to coincide. By
injectivity the original pair agrees after the sign symmetry.
Conversely Proposition~\ref{prop:weights} already proves the useful
identity
\begin{equation}\label{eq:four}
 g(\lambda,\lambda,\HH a)=Q(a)
 \quad\text{for}\quad
 0\le a\le 2\min\{A-B,B-2,C,D\},\qquad
 \lambda=(A,B,2^C,1^D).
\end{equation}

\section{Equality and the first leg beyond the range}\label{sec:equality}

To prove necessity in \eqref{eq:gaps} we compare two counts
\emph{before} division by $1+t$. For a square $S^\lambda\otimes
S^\lambda$ write
\[
 D_j=[t^jx^0](1+t)\Phi_2-(G_j+G_{j-1}),\qquad
 E_j=Q(j)-G_j.
\]
Then $D_j=E_j+E_{j-1}$, with $E_{-1}=0$. To detect a strict
deficit at an even leg it will matter how the first two nonzero
$D_j$ compare.

\subsection{One small gap}
Fix $m\ge0$ and consider a double hook for which one gap equals
$m$ and the other three are at least $2m+2$. After transposing if
needed, the small gap is either $B-2$ or $A-B$.
We claim that
\begin{equation}\label{eq:loss}
\begin{array}{c|cc}
 \text{small gap}&D_{2m+1}&\text{lower bound for }D_{2m+2}\\ \hline
 B-2=m & 2m+1 & 2m+3\\
 A-B=m & m+1  & m+2
\end{array}
\end{equation}

For either degree $j=2m+1,2m+2$, Lemma~\ref{lem:half} limits each
relevant length to $m+1$. The square stays intact since removing $(2,2)$
would remove $C+1\ge2m+3$ boxes from its column. Write $(l_1,l_2,l_3,l_4)$ for the common row and column
margins of a balanced matrix, in the order $R_1,R_2,C_1,C_2$.
The unrestricted comparison treats the skew function as
\[
                  P=h_{l_1}h_{l_2}e_{l_3}e_{l_4}.
\]
Recall the involution $\omega(s_\beta)=s_{\beta'}$
from \S\ref{sec:symmetric}.
For each fixed margin vector the matrix count is $\ip{P}{\omega P}$
by \eqref{eq:cap}. The corresponding term of \eqref{eq:rest} is
$\ip{s_{\lambda/\alpha}}{\omega s_{\lambda/\alpha}}$ for a valid
removal, and zero if there is no such $\alpha$.
For $B-2=m$ the removal is invalid exactly when $l_2=m+1$.
For $A-B=m$ it is invalid exactly when $l_1=m+1$ and $l_2=0$,
because the first remaining row would be shorter than the second.

There is one other possible difference between the two counts.
If $A-B=m$, $l_1=m+1$ and $l_2=k\ge1$, the two row segments
overlap in one column. By skew Jacobi--Trudi
\cite[I, (5.4)]{Macdonald} their factor becomes
$\det\bigl(\begin{smallmatrix}h_{m+1}&h_{m+1+k}\\ 1&h_k\end{smallmatrix}\bigr)
=h_{m+1}h_k-h_{m+1+k}$. Thus the actual skew
function is $P-Z$, with $Z=h_{m+1+k}e_{l_3}e_{l_4}$.
Since $P-Z$ and $Z$ have nonnegative Schur coefficients, replacing $P$ by $P-Z$
can only decrease $\ip{P}{\omega P}$. Moreover,
$\ip{Z}{\omega P}=0$ when $j=2m+1$. Indeed, by Pieri a common
constituent would have first row at least $m+1+k$ and first column
at least $m+1$, requiring at least $2m+1+k$ boxes.
This also forces
$\ip{Z}{\omega Z}=0$, since $P-Z$ has nonnegative Schur coefficients.
Thus at the odd degree the overlap costs nothing. At the even degree
counting invalid margins alone gives a lower bound for the deficit.

Suppose $l_i=m+1$ at degree $2m+1$. The union of row $i$ and
column $i$ has sum $2m+2-m_{ii}$, so $m_{ii}=1$ and every other
entry outside this union vanishes. Balance now says that
$m_{ik}=m_{ki}$ for $k\ne i$. There are two unrestricted pairs
and one binary pair joining $i$ to the other index of its kind.
The three values sum to $m$. For $i=2$ this gives $(m+1)+m=2m+1$
possibilities, according as the binary value is zero or one.
For $i=1$ invalidity requires $l_2=0$, forcing the binary value
to be zero and leaving $m+1$ possibilities. At degree $2m+2$ take
just the matrices of this form with $m_{ii}=0$ and the three values
summing to $m+1$. The counts become $2m+3$ and $m+2$, respectively.
This proves \eqref{eq:loss}.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:four}]
Assume $a=b>0$. We have seen that equality requires $\lambda=\mu$.
Put $m=\lceil b/2\rceil-1$, so $b=2m+1$ or $2m+2$. For a diagram
as in \eqref{eq:loss}, \eqref{eq:four} gives $E_{2m}=0$. Hence
\[
 E_{2m+1}=D_{2m+1}>0,\qquad
 E_{2m+2}=D_{2m+2}-D_{2m+1}>0.
\]

If any gap of the original double hook is at most $m$, we can
enlarge it to $m$ and make each other gap at least $2m+2$.
Indeed, adding $(x+y,y)$ for $x,y\ge0$ increases $A-B$ by $x$
and $B-2$ by $y$. The conjugate operation independently increases
$D$ and $C$. If the original diagram is a hook, first use
$y=m+2-\lambda_2$ and $x$ sufficiently large to create a double
hook with $B-2=m$. Then enlarge the two column gaps.
All operations are applied to both factors as in \eqref{eq:semi}
and preserve the leg. Since the enlarged pair falls strictly short
of $Q(b)$, the original pair does too.

It remains to determine the size required by \eqref{eq:gaps}.
For $s=\lceil b/2\rceil$ the least possible size is
\[
  n=4+(A-B)+2(B-2)+2C+D\ \ge\ 4+6s .
\]
The partition $\lambda_s$ attains this minimum. Lengthening its
first row by $n-4-6s$ preserves all four lower bounds whenever
$n\ge4+6s$. Conjugate one factor and the hook back if $a>b$.
Finally the case $b=0$ is the multiplicity of the trivial character
in a product of two self-dual irreducibles.
\end{proof}

\subsection{The first leg beyond equality}
\begin{proof}[Proof of Proposition~\ref{prop:next}]
For $\lambda_m=(2m+2,m+2,2^m,1^m)$ all four gaps equal $m$. At degree $2m+1$ at most one margin
can equal $m+1$. For removals preserving the square, the four
invalidity conditions are therefore disjoint. The odd-degree
calculation in \eqref{eq:loss} and its transpose give a loss of
$2(2m+1)+2(m+1)=6m+4$. The same overlap argument applies to the
columns by conjugation. There is exactly one additional removal
meeting the square. Removing $(2,2)$ forces all boxes to its right
and below it, using up the entire $2m+1$ boxes. This skew diagram
is a translate of the self-conjugate hook $(m+1,1^m)$ and contributes
one to \eqref{eq:rest}. Thus $D_{2m+1}=6m+3$. Since $E_{2m}=0$,
this is also $E_{2m+1}$.
\end{proof}

\Needspace{10\baselineskip}
\paragraph{Numerical example.}
For $m=10$ one can check the last calculation directly from
\eqref{eq:rest}. The table gives the number of subdiagrams
$\alpha\subseteq\lambda_{10}$ of size $64-j$, including those
whose inner product vanishes, and the sum of the inner products.
\begin{center}
\begin{tabular}{@{}rrrrr@{}}
\toprule
$j$ & Number of $\alpha$ & $G_j+G_{j-1}$ & $G_j$ & $Q(j)-G_j$\\
\midrule
20 & $1\,081$ & $52\,958$ & $29\,131$ & 0\\
21 & $1\,131$ & $64\,341$ & $35\,210$ & 63\\
\bottomrule
\end{tabular}
\end{center}
In particular $G_{21}=64\,341-29\,131=35\,210$. The proof of
Proposition~\ref{prop:next} gives the difference $63=6\cdot10+3$
without enumerating subdiagrams.

\appendix
\section{Dimension ratios for Littlewood--Richardson coefficients}
\label{app:lr}

Write $f^\rho=\dim S^\rho$. This is the number of standard Young
tableaux of shape $\rho$ \cite[I, (7.6)(ii) and \S7, Ex.~6]{Macdonald}. For $|\lambda|=N=|\mu|+|\nu|$,
restriction to $S_{|\mu|}\times S_{|\nu|}$ gives
\[
 c^\lambda_{\mu\nu}\le
 \mathcal R(\lambda,\mu,\nu):=\frac{f^\lambda}{f^\mu f^\nu}.
\]
Our $\mathcal R$ abbreviates the dimension ratio in
\cite[Conj.~4.6]{Panova}. Larocca and Havl\'{\i}\v{c}ek
\cite[preprint, Hypothesis~1]{LH} ask for a randomized polynomial-time algorithm
under the promise that this ratio is polynomially bounded.
Panova's formulation asks for a classical algorithm with running time
$O(\mathcal R(\lambda,\mu,\nu)\operatorname{poly}(N))$.
Here we address the question immediately following that conjecture.
We construct two families with polynomially growing ratio and growing
$\ell(\lambda)$. For the dimension estimates motivating this question
see \cite[Examples~3.7--3.8]{Panova}.

In the tableau form of the Littlewood--Richardson rule
\cite[I, \S9, (9.2)]{Macdonald}, $c^\lambda_{\mu\nu}$
counts fillings of $\lambda/\mu$ with $\nu_i$ copies of $i$, weakly increasing along
rows and strictly increasing down columns. In the word read right to
left along each row, starting at the top, each prefix must contain
at least as many $i$'s as $(i+1)$'s for every $i$. This is the
\emph{ballot condition}, called the lattice permutation condition
in \cite[I, \S9]{Macdonald}. We use the hook-length formula
\cite[(4.12)]{FH}, originally proved by Frame, Robinson and Thrall
\cite[Thm.~1, (2.4)]{FRT},
\[
 f^\rho=\frac{|\rho|!}{\prod_{(i,j)\in\rho}
             (\rho_i-j+\rho'_j-i+1)}.
\]
Each factor in the denominator counts the box itself and the boxes
strictly to its right or strictly below it in its row or column.

\subsection{Prescribing the coefficient}\label{app:padding}
For $\rho\vdash u$ and $T>u$ we define the enlargement
\[
 E_T(\rho)=(T+1,\rho_1+1,\ldots,\rho_{\ell(\rho)}+1,
                              1^{T-1-\ell(\rho)}).
\]
This shifts $\rho$ down and to the right by one box and adjoins
an outer hook of size $2T$. The result has $T$ rows and $2T+u$ boxes. For example,
$E_5((2,1))=(6,3,2,1,1)$.

\Needspace{11\baselineskip}
\begin{prop}\label{prop:padding}
Let $\alpha\vdash v$, $\beta\vdash w$, $\gamma\vdash m=v+w\ge1$.
Set $T=(m+2)^{m^2}$ and
\[
 \mu=E_T(\alpha),\quad \nu=E_T(\beta),\quad
 \lambda=E_{2T}(\gamma),\quad N=4T+m .
\]
Then $c^\lambda_{\mu\nu}=c^\gamma_{\alpha\beta}$,
$\ell(\lambda)=2T$, and, uniformly as $m\to\infty$,
\[
             \mathcal R(\lambda,\mu,\nu)=N^{1/2+o(1)}.
\]
All three dimensions are exponential in $N$.
\end{prop}

\begin{proof}
When $\lambda_1=\mu_1+\nu_1$, deleting the first row of each
partition preserves $c^\lambda_{\mu\nu}$. For a positive coefficient
this is the case $r=1$, $i=j=k=1$ of \cite[Thm.~1.7]{CJM}. We give
the bijection also for vanishing coefficients. The first skew row
has length $\nu_1$.
It must consist of ones by the ballot condition, using all of them.
Deleting that row from each partition and lowering the remaining
letters by one gives a bijection of tableaux. In the reverse direction
there are enough initial ones since $\nu_1\ge\nu_2$. By conjugation
one may likewise delete the first columns when their lengths add.
For the three enlarged diagrams the first columns have lengths
$2T,T,T$. After their deletion the first rows have lengths $2T,T,T$.
Deleting these in turn leaves exactly $\gamma,\alpha,\beta$.

The bare outer hook $(T+1,1^{T-1})$ has dimension
$\binom{2T-1}{T}$. The hooks of boxes inside the translated copy of
$\rho$ have their original lengths. In the outer hook the affected
lengths were at least $T-u$, and the total of their increases is $2u$.
Taking logarithms of the changed factors gives, for $T>2u$,
\begin{equation}\label{eq:pad}
 f^{E_T(\rho)}
  =\binom{2T+u}{u}\binom{2T-1}{T} f^\rho
      \exp\!\bigl(O(u/T)\bigr).
\end{equation}
Here the binomial factor $\binom{2T+u}{u}$ comes from the factorials
in the hook-length formula.

Since $m^2/T\to0$, the three factors of this last type have quotient
$(1+o(1))2^m/\binom{m}{v}$. Stirling's formula for the other
binomial coefficients gives
\[
 \frac{\binom{4T-1}{2T}}{\binom{2T-1}{T}^{\,2}}
      \sim\sqrt{2\pi T},\qquad
 \mathcal R(\lambda,\mu,\nu)
   =(1+o(1))\sqrt{2\pi T}\,
        \frac{2^m}{\binom{m}{v}}\frac{f^\gamma}{f^\alpha f^\beta}.
\]
The regular representation of $S_u$ contains each $S^\eta$ with
multiplicity $f^\eta$ \cite[Cor.~2.18 and (2.19)]{FH}. Hence
$\sum_{\eta\vdash u}(f^\eta)^2=u!$, so $1\le f^\rho\le\sqrt{u!}$
for $\rho\vdash u$. Thus the logarithm
of the factor multiplying $\sqrt{2\pi T}$ is $O(m\log(m+2))$,
which is $o(\log T)$. This proves the ratio estimate. In
\eqref{eq:pad} the central binomial coefficient has logarithm of
order $T$, and the remaining logarithms are $o(T)$.
\end{proof}

The construction preserves any prescribed coefficient, but its new
size grows faster than any polynomial in $m$. The next family gives
both a growing coefficient and an explicit polynomial order for
the ratio with a much smaller change of scale.

\Needspace{16\baselineskip}
\subsection{A cubic dimension ratio}
\begin{prop}\label{prop:cubic}
For $s\ge1$ put $T=s^2$ and
\[
 \alpha=(T+2s,T+s,T,1^T),\qquad
 \gamma=(2T+3s,2T+2s,2T+s,1^{2T}).
\]
Then $N=|\gamma|=8s^2+6s$, $\ell(\gamma)=2T+3$, and
\[
       c^\gamma_{\alpha\alpha}=s+1,\qquad
       \mathcal R(\gamma,\alpha,\alpha)=\Theta(N^3).
\]
\end{prop}

\begin{proof}
Each of the top three skew rows has length $T+s$. By the ballot
condition the $i$th row can contain no letter greater than $i$.
These three rows therefore exhaust the ones, twos and threes,
whose total number is $3(T+s)$. Consecutive rows among the three
overlap in $T$ columns. The first row is all ones, so the second
contains at least $T$ twos. If it has $T+j$ twos, the rows in
left-to-right order must be
\[
 \begin{array}{rl}
  \text{row 1}&1^{T+s}\\
  \text{row 2}&1^{s-j}\,2^{T+j}\\
  \text{row 3}&1^j\,2^{s-j}\,3^T
 \end{array}
 \qquad (0\le j\le s).
\]
\par\Needspace{12\baselineskip}
Each choice is column-strict on both overlaps. In the reading word
the initial $T+s$ ones cover the first $T+j$ twos, which in turn
cover the $T$ threes. By the time the remaining twos are read there
are $T+2s-j\ge T+s$ ones. The $T$ remaining boxes form a single
column filled successively by $4,\ldots,T+3$. Thus all $s+1$
choices work. Figure~\ref{fig:tableaux} illustrates the choice of $j$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.40cm,y=-.40cm,every node/.style={font=\small}]
 \foreach \k in {0,1,2}{
  \begin{scope}[shift={({13*\k},0)}]
   \foreach \row/\offset in {0/4,1/2,2/0}{
    \foreach \col in {0,...,5}{
     \pgfmathtruncatemacro{\lettervalue}{\row==0 ? 1 :
      (\row==1 ? (\col<2-\k ? 1 : 2) : (\col<\k ? 1 : (\col<2 ? 2 : 3)))}
     \ifcase\lettervalue\or\def\shadecell{ink!9}\or
       \def\shadecell{teal!19}\or\def\shadecell{rust!17}\fi
     \draw[ink,thin,fill=\shadecell] (\offset+\col,\row)
       rectangle ++(1,1) node[midway,text=black] {$\lettervalue$};
    }
   }
   \node at (5,4) {$j=\k$};
  \end{scope}
 }
\end{tikzpicture}
\caption{The three fillings for $s=2$ and $T=4$. Only the top three
skew rows are shown. The second row has $4+j$ twos, and the third
row begins with $j$ ones. The lower column is identical in all three
tableaux.}\label{fig:tableaux}
\end{figure}

For either partition $\rho=(x,y,z,1^l)$ of size $v$ the hook-length
formula simplifies to
\[
 f^\rho=\frac{v!}{x!\,y!\,z!\,l!}\,
 \frac{z(x-y+1)(x-z+2)(y-z+1)}
      {(x+1)(x+l+2)(y+l+1)(z+l)} .
\]
All four lengths are $v/4+O(\sqrt v)$, so Stirling's formula gives
$\Theta(4^v v^{-3/2})$ for the multinomial factor. Each of the three
differences in the numerator is of order $\sqrt v$. The second
factor is therefore $\Theta(v^{-3/2})$. Using $v=N$ and $v=N/2$
in $f^\rho=\Theta(4^v v^{-3})$ gives the claimed ratio.
\end{proof}

\Needspace{23\baselineskip}
\section*{Index of notation}
\pdfbookmark[1]{Index of notation}{symbols}
Page numbers link to the definitions.
\begin{center}
\small
\renewcommand{\arraystretch}{1.32}
\begin{tabular}{@{}p{.225\linewidth}p{.655\linewidth}r@{}}
\toprule
Symbol & Meaning & Page\\
\midrule
$g(\lambda,\mu,\nu)$ & Kronecker coefficient & \pageref{sec:intro}\\
$\HH a,\ d(\lambda)$ & Hook of leg length $a$ and Durfee rank & \pageref{sec:intro}\\
$p_i,q_i$ & Arm and leg lengths at the $i$th diagonal box & \pageref{sec:intro}\\
$k,L$ & Rank bound and bit length of $n$ & \pageref{thm:main}\\
$G_{\lambda,\mu}(t)$ & Polynomial of all hook multiplicities & \pageref{sec:hookintro}\\
$R,\varepsilon_R$ & Ordered list of block sizes and its sign & \pageref{eq:list}\\
$\mathcal M(R,S)$ & Nonnegative integer matrices with margins $R,S$ & \pageref{eq:finite}\\
$h(M),w(M)$ & Number of occupied cells and least degree contributed by $M$ & \pageref{eq:finite}\\
$b,\ M_r(n,a)$ & Shorter of the arm and leg, and maximum at rank at most $r$ & \pageref{sec:extremal}\\
$Q(j)$ & Quartic upper bound for double hooks & \pageref{eq:Q}\\
$\lambda_m$ & Self-conjugate double hook with four equal gaps & \pageref{prop:next}\\
$u(\lambda),K(\lambda)$ & Extensions of the Durfee square and minimum gap & \pageref{eq:lengths}\\
$X_R$ & Signed Young permutation module for the list $R$ & \pageref{eq:schur}\\
$N(R,S,T),\mathcal B$ & Count of arrays with given margins, and set of sign cells & \pageref{prop:arrays}\\
$U_i,V_i$ & Prescribed total for a pair of planes and cap on its even plane & \pageref{eq:paired}\\
$Az=\mathbf b$ & System for fixed permutations, including the slacks & \pageref{eq:paired}\\
$C_j(c)$ & Signed count at carry $c$ after $j$ binary digits & \pageref{eq:inv}\\
$M_j$ & Matrix for the transition at digit $j$ & \pageref{eq:tree}\\
$B(t)$ & Kronecker coefficient under simultaneous growth & \pageref{eq:family}\\
$G_j$ & Multiplicity of $\HH j$ for a fixed pair of partitions & \pageref{eq:wedge}\\
$\Delta,\Phi_r$ & Excess vector and flow generating function & \pageref{eq:product}\\
$F_h$ & Multiplicity series for the weight $(h,h,h)$ & \pageref{sec:series}\\
$P_h$ & Numerator matrix for the flow series & \pageref{def:Ph}\\
$D_j,E_j$ & Deficits before and after division by $1+t$ & \pageref{sec:equality}\\
$\mathcal R(\lambda,\mu,\nu)$ & Ratio of dimensions for a Littlewood--Richardson coefficient & \pageref{app:lr}\\
$E_T(\rho)$ & Partition obtained by adjoining an outer hook of size $2T$ & \pageref{app:padding}\\
\bottomrule
\end{tabular}
\end{center}

\clearpage
\printbibliography
\end{document}